\documentclass[12pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.16in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Michael Yampolsky},
  pdftitle={Computability of the measure of hyperbolic parameters in the logistic family}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Hlog}{{H_{\text{logistic}}}}
\newcommand{\Elog}{{S}_\text{logistic}}

\title[Measure of hyperbolic parameters]{Computability of the measure of hyperbolic parameters in the logistic family}
\author{Michael Yampolsky}
\date{\today}

\begin{document}

\begin{abstract}
 We show that the Lebesgue measure of the set of parameters for which the logistic map has an
attracting periodic orbit is a computable real. 
\end{abstract}
\maketitle

\section{Introduction}
For a set $A\subset\R$, we will let $|A|$ denote its Lebesgue measure.

For \(0\leq \lambda\leq 1\), set $$f_\lambda(x)=4\lambda x(1-x)\text{ on }
[0,1].$$ Call a parameter $\lambda$ \emph{hyperbolic}, or \emph{regular}, if
\(f_\lambda\) has a periodic orbit whose multiplier has absolute value
strictly less than one.
Let \(\Hlog\subset[0,1]\) denote the set of regular parameters. 
 A parameter $\lambda$ is \emph{stochastic} if $f_\lambda$ has an absolutely continuous invariant probability measure. The set of such parameters will be denoted $\Elog$; it obviously lies in the complement of \(\Hlog\).
The set $\Hlog$ is open and thus $|\Hlog|>0$.  The set $\Elog$ also has positive Lebesgue measure -- this was established by Jakobson in 1981 \cite{Jakobson}.

A fundamental result of Lyubich \cite{LyubichRS} states:
\begin{theorem}
  The union $\Hlog\cup\Elog$ has full Lebesgue measure in $[0,1]$.
  \end{theorem}

There have been numerous recent attempts to bound the size of $|\Hlog|$. Each interval of attracting parameters can be
rigorously approximated from inside by
verifying the persistence of an attracting orbit. This gives lower bounds on $|\Hlog|$. 
Tucker and Wilczak \cite{TW} used interval arithmetic
to prove \(|\Hlog|>0.9034855271\) in our parametrization of the logistic family. Galias \cite{Galias}
improved the bound to \(|\Hlog|>0.90349003425\) and extrapolated a value of
about \(0.90349007525\) from the observed distribution of window widths.

From the complementary side,
Luzzatto and Takahasi \cite{LuzzattoTakahasi} obtained the explicit
lower bound \(10^{-5000}\) for the stochastic set in the family
\(x\mapsto x^2-t\). Shishikura \cite{Shishikura} proposed improving this
estimate using Yoccoz puzzles and parapuzzles. Pilarczyk, Palczewski and
Luzzatto \cite[\S~7]{PilarczykPalczewskiLuzzatto} survey quantitative work
on the stochastic set and develop rigorous estimates of expansion for use
in parameter exclusion.

One may argue that while there is much interest in the methodology of estimating $|\Hlog|=1-|\Elog|$, the exact value is of a lesser intrinsic importance, since it depends on the parametrization of the family. However, since attempts have been made at rigorous numerical upper and lower bounds, the natural question is: {\bf can $|\Hlog|$ be estimated in principle with any given precision?} This question is independent of the parametrization. And a negative answer would imply that the attempts of bounding the value of $|\Hlog|$ or $|\Elog|$ precisely would eventually fail. The question is formalized in the language of computable analysis, going back to the seminal paper of Turing \cite{Turing}. A number $x\in\R$ is called \emph{computable} if there exists an algorithm, which takes a single natural input  $n$ and  outputs a rational number $d_n$ such that
$|x-d_n|<2^{-n}.$ The main result of this paper comes as a welcome news:

\begin{theorem}[{\bf Main Theorem}]\label{thm:main}
The real number \(|\Hlog|\) is computable.
\end{theorem}

Computing an upper bound on $|\Hlog|$ is, of course, more challenging than a lower bound. However, a certified estimate can be carried out along the lines of the proof of the Main Theorem which comfortably improves on the previously published bounds -- see the Appendix to this paper.

To obtain upper approximations, we use Lyubich's real parapuzzle tilings
\cite{LyubichIII}. A deep tile is an interval specified by a finite
critical-orbit itinerary. An attracting parameter in such a tile must
eventually enter a central piece, and central pieces occupy an exponentially
small fraction of their parent tiles. This estimate is first applied in a
fixed wake. To sum it over finite renormalizations, we use uniform
quasisymmetry of the iterated straightenings and a disjoint attracting
interval in each renormalization window \cite{LyubichRS}. Finite
renormalizability and recurrence of the critical point give coverage of
almost every nonregular parameter \cite{LyubichRS,AvilaMoreira}.

\subsection*{AI assistance} The problem was previously posed by the author, together with a potential strategy. The proof was fleshed out by OpenAI ChatGPT Astra. 

\section{A few preliminaries}\label{sec:criterion}
A real number $x$ is \emph{lower semicomputable} if there is an algorithm which outputs an increasing sequence of rational numbers
$\{l_k\}$ with $$l_k\nearrow x.$$
Similarly, a number $x$ is \emph{upper semicomputable}  if there is an algorithm outputting rationals
$\{u_k\}$ with $$u_k\searrow x.$$
 Note that $x$ is simultaneously upper and lower semicomputability if and only if it is computable. The ''if'' direction is obvious. For the ''only if'' direction, to obtain a $2^{-n}$-approximation of $x$, run the algorithms outputting sequences $l_k\nearrow x$ and $u_k\searrow x$ and
halt and output $l_k$ when $|l_k-u_k|<2^{-n}$.

A subset of a bounded rational interval \(K\) is \emph{effectively open}
if an algorithm enumerates rational open intervals whose union, relative
to \(K\), is the set. Its measure is lower semicomputable, since we can
measure the union of the first \(s\) intervals. 

A collection of numbers $\{x_j\}$ is \emph{uniformly computable (lower/upper semicomputable)} if each $x_j$ is computed (lower/upper semicomputed) by the same algorithm -- which only needs to be given the index $j$ as an additional input. Similarly, a collection of 
sets $\{S_j\}$ is \emph{uniformly effectively open} if a single algorithm works for all of them (again, with $j$ as an extra input).

Let us state the following Lemma for ease of reference:
\begin{lemma}\label{lem:criterion}
Let \(H\) be effectively open in \(K\), and write \(N=K\setminus H\).
Suppose that \((U_m)_{m\geq1}\) is uniformly effectively open in \(K\) and
\[
   |N\setminus U_m|=0,\qquad |H\cap U_m|\leq B\theta^m
   \qquad(m\geq1)
\]
for fixed \(B<\infty\) and \(0<\theta<1\). Then \(|H|\) is computable.
\end{lemma}

\begin{proof}
Fix rationals \(B_*>B\) and \(\theta<\theta_*<1\). Given a positive
rational \(\varepsilon\), choose \(m\) so that \(e_m=B_*\theta_*^m<
\varepsilon/2\). Let \(l_s\) and \(u_s\) be the lengths of the finite
unions enumerated in \(H\) and \(U_m\) by stage \(s\). Since
\(|U_m|=|N|+|H\cap U_m|\), we obtain the rational enclosure
\[
              l_s\leq |H|\leq |K|-u_s+e_m.
\]
Its width decreases to \(e_m-|H\cap U_m|\leq e_m\). Stop when the
width is less than \(\varepsilon\) and return the midpoint.
\end{proof}

For convenience of reference, we first work with \(P_c(x)=x^2+c\) on \(K=[-2,0]\), and will switch to the parametrization $f_\lambda$ in the end. 
We similarly denote \(H\subset K\) the set of parameters with an attracting 
cycle on the real line, and put \(N=K\setminus H\). For each \(k\), real quantifier
elimination computes the semialgebraic set
\[
  \{c\in K:\exists x\in\R,\quad P_c^k(x)=x,\quad |(P_c^k)'(x)|<1\}.
\]
This is open relative to \(K\) by persistence of an attracting cycle.
Taking the union over \(k\) gives an effective enumeration of \(H\) which is thus effectively open.

\section{The real parapuzzle in a fixed wake}\label{sec:parapuzzle}

Let the Misiurewicz parameter \(d\) be the real tip of the period-two Mandelbrot copy, and put
\(J=(-2,d)\). With \(\alpha(c)=(1-\sqrt{1-4c})/2\) denoting the dividing
fixed point, \(P_d^2(0)=-\alpha(d)\). Thus \(d\) is the unique root of
\(c^3+2c^2+2c+2=0\) in \((-2,-1)\). The interval \([d,-3/4)\) is in the
period-two copy, while \(-3/4<c<1/4\) has an attracting fixed point.

Use Lyubich's parapuzzle tiling in the Misiurewicz wake attached to
\(d\). Write \(\mathcal D_j\) for the real intervals of its \(j\)-th
tiling that meet \(J\), starting with \(j=1\). They are pairwise
disjoint at each level. 
A tile meeting the real line is a conjugation-symmetric Jordan domain,
so its trace is an interval. The wake ends at \(d\) on the right, and
\(-2\) lies in no first-level tile since its critical orbit never
returns to the initial critical piece. Hence these traces lie in \(J\).

A tile \(I\in\mathcal D_j\) carries a first return map. Its central
subinterval \(\Pi(I)\) consists of parameters for which the image of
the critical point under that return belongs to the branch containing
the critical point. The real estimate in the proof of
\cite[Theorem~5.1]{LyubichIII} gives constants \(C>0\) and \(0<q<1\)
such that
\begin{equation}\label{eq:central}
            |\Pi(I)|\leq Cq^j |I|,\qquad I\in\mathcal D_j .
\end{equation}
See also \cite[Theorem~2.25]{AvilaLyubichMelo}. The index \(j\) counts
whole central cascades. We next describe how to recognize this index
by a finite test on the real critical orbit.

\begin{lemma}\label{lem:tiles}
There are uniformly effectively open sets \(A_m\subset J\) and a single
countable set \(E\subset J\) with the following properties for each
\(m\geq1\).
\begin{enumerate}
\item Every recurrent, nonrenormalizable parameter in
      \(J\setminus(H\cup E)\) belongs to \(A_m\).
\item Every parameter in \((H\cap A_m)\setminus E\) belongs to
      \(\Pi(I)\) for some \(I\in\mathcal D_j\) with \(j\geq m\).
\end{enumerate}
\end{lemma}

\begin{proof}
We give the real first-return construction explicitly. For \(c\in J\),
write \(F=P_c\) and \(\alpha=\alpha(c)\). The initial period-two puzzle uses \(F^2\).
Since \(F^2(0)>-\alpha\), its first image of \(0\) lies in the puzzle
piece immediately to the right of \((\alpha,-\alpha)\). The initial
critical piece is the pullback of that piece under \(F^2\) containing \(0\)
\cite[\S\S3.1--3.2]{LyubichII}. Its real interior is
\(I_0=(-a_0,a_0)\), where \(a_0\) is the unique solution of
\[
          0<a_0<-\alpha,\qquad F^2(a_0)=-\alpha .
\]
Indeed, \(F^2\) decreases strictly on \([0,-\alpha]\) and
\(F^2(-\alpha)=\alpha\).

Given \(I_i=(-a_i,a_i)\), let \(r_i\) be the first positive return time
of \(0\) to \(I_i\), when it exists. The next interval \(I_{i+1}\) is the
component of \(F^{-r_i}(I_i)\) containing \(0\). Its right endpoint
\(a_{i+1}\) is the least positive root of \(F^{r_i}(x)=\pm a_i\).
These are precisely the critical pullbacks in the principal nest
\cite[\S3.1]{LyubichII}. They are nested, and every endpoint eventually
maps to \(\alpha\). The return to \(I_i\) is central when
\(F^{r_i}(0)\in I_{i+1}\). In that case \(r_{i+1}=r_i\). At a noncentral
return the next return time, if defined, is strictly larger.

Group the consecutive equal return times into blocks. The first
defined time supplies a level-one tile. Each subsequent block starts
when a noncentral return is followed by a landing in the last interval
of that cascade. This is the subdivision by first landing in
\cite[\S3.4 and \S3.6, (3.17)--(3.19)]{LyubichIII}. Thus, away from
puzzle boundaries, the first return in the \(j\)-th block is the
critical return tested by \(\Pi(I)\) on a tile of \(\mathcal D_j\).
The union of the level-\(m\) tiles is all we need. To recognize it
away from the boundaries, it suffices to see \(m\) distinct return times.

Let \(E\) consist of parameters in \(J\) for which \(F^n(0)=\alpha(c)\)
for some \(n\). For each \(n\) these parameters are zeros of the nonzero
polynomial \(P_c^{n+1}(0)-P_c^n(0)\), so \(E\) is countable. A real
critical orbit meeting a puzzle cut eventually lands on \(\alpha\),
since the cuts are pullbacks of the rays landing there and
equipotentials miss the filled Julia set.

For a proposed finite list \(r_0,\ldots,r_k\), impose at each step
\[
 |F^h(0)|>a_i\quad(1\le h<r_i),\qquad |F^{r_i}(0)|<a_i,
\]
together with the endpoint conditions above. Specifying the least
positive root uses a single universal quantifier over smaller positive
reals. All these tests are first-order over the real field. Enumerate
the interiors of the resulting semialgebraic parameter sets over all
lists having at least \(m\) distinct entries. Real quantifier elimination
makes their union \(A_m\) uniformly effectively open.

For \(c\notin E\), each first-return comparison is strict and every
real root of the endpoint equations is simple. Indeed, a multiple root
of \(F^{r_i}(x)=\pm a_i\) would pass through the critical point before
reaching the endpoint, giving a critical iterate that eventually lands
on \(\alpha\). The ordered roots and the strict comparisons thus
persist on a neighborhood of \(c\). For such parameters membership in
\(A_m\) is exactly the existence of a finite return list with \(m\)
distinct times.

If \(0\) is recurrent, it returns to every \(I_i\). If the return
times eventually stabilize, the nest ends with an infinite central
cascade and \(F\) is renormalizable \cite[Proposition~3.2]{LyubichII}.
This proves the first assertion.

Finally suppose \(c\in(H\cap A_m)\setminus E\), and let \(p\) be the
attracting period. The immediate basin of the cycle contains a critical
point, necessarily \(0\). Its component containing \(0\) is invariant
under \(F^p\). Every critical puzzle piece contains this component,
since its boundary misses bounded Fatou components. Hence \(F^p(0)\)
lies in every \(I_i\). All return times exist and are at most \(p\).
Their nondecreasing sequence has a final, infinite block of equal
times. Its index is at least \(m\), and its first return is central.
This proves the second assertion.
\end{proof}

\section{Uniform estimates over finite renormalizations}

For each distinct real finite-renormalization window \(W\), let \(T_W\)
denote the inverse of its iterated straightening. It is a monotone
homeomorphism from \([-2,1/4]\) onto \(W\), with the continuous
extension at a satellite root. We include the identity for zero
renormalizations. Each window is indexed once, by the center of the
hyperbolic component corresponding to the main cardioid. Put
\(J_W=T_W(K)\).

Apply \cite[Theorem~1.5]{LyubichRS} on a fixed truncation
\([-2,1/4-\varepsilon]\) containing \(K\), for instance with
\(\varepsilon=1/8\). Uniform quasisymmetry passes to the inverse maps
and to their restrictions to \(K\).
In particular, for some \(M\geq1\) the ratio of the image lengths of
the two halves of any interval in \(K\) lies in \([1/M,M]\), for every
\(W\). Each dyadic subdivision therefore reduces the image length by a
factor between \(1/(1+M)\) and \(M/(1+M)\). Covering \(I'\subseteq I\)
by at most two dyadic subintervals of \(I\) of length between \(|I'|\)
and \(2|I'|\) gives constants \(C_1,\gamma>0\), independent of \(W\),
such that
\begin{equation}\label{eq:qs}
       |T_W(I')|\leq C_1
           \left(\frac{|I'|}{|I|}\right)^\gamma |T_W(I)|,
       \qquad I'\subseteq I\subseteq K .
\end{equation}

\begin{lemma}\label{lem:tail}
For \(U_m=K\cap\bigcup_W T_W(A_m)\), one has
\[
      |N\setminus U_m|=0,\qquad |H\cap U_m|\leq B\theta^m
\]
with constants \(B<\infty\) and \(0<\theta<1\) independent of \(m\).
\end{lemma}

\begin{proof}
The dyadic subinterval \(S=[-1/2,-1/4]\) of \(K\) consists of maps
with an attracting fixed point. Each \(T_W(S)\) lies in the hyperbolic
component whose center labels \(W\), including the period-one component
for the identity. These intervals are disjoint. Since \(S\) is a dyadic
interval of depth three in \(K\), the preceding estimate on halves gives
\[
       |T_W(S)|\geq(1+M)^{-3}|J_W|,
       \qquad \sum_W|J_W|\leq (1+M)^3\,|[-2,1/4]|.
\]
This accounts also for windows contained in other windows.

Attracting cycles correspond under straightening. Indeed, the critical
orbit of the restrictive return stays in its compact filled Julia set.
If the original map has an attracting cycle, that cycle attracts the
critical orbit, and the return map has an attracting cycle in the
little filled Julia set. The hybrid conjugacy is conformal in its
interior. Conversely, an attracting cycle of the return map is
attracting for the original map. Thus, apart from the countable union
of the sets \(T_W(E)\), Lemma~\ref{lem:tiles} covers \(H\cap U_m\) by
the intervals \(T_W(\Pi(I))\) with \(I\in\mathcal D_j\), \(j\geq m\).
Set \(\theta=q^\gamma\). Equations \eqref{eq:central} and \eqref{eq:qs}
give \(|T_W(\Pi(I))|\leq C_1C^\gamma\theta^j |T_W(I)|\).
For each \(W,j\) the \(T_W(I)\) are disjoint subintervals of \(J_W\).
Consequently
\[
       |H\cap U_m|\leq
       \frac{C_1 C^\gamma}{1-\theta}
       \left(\sum_W |J_W|\right)\theta^m .
\]

For coverage, discard from \(N\) its infinitely renormalizable
parameters and those with nonrecurrent critical point. Both exceptions
are null in the original parameter by \cite[Theorem~1.3]{LyubichRS}
and \cite[Theorem~B]{AvilaMoreira}, respectively. Write any remaining
parameter as \(T_W(b)\), with \(b\) its terminal straightening. To see
that recurrence passes to \(P_b\), let \(Q\) be the final restrictive
interval and \(p\) its return period. The point \(0\) is interior to
\(Q\), and the intervals \(P_c^i(Q)\), \(0\leq i<p\), have disjoint
interiors. A sufficiently small neighborhood of \(0\) misses all
\(P_c^i(Q)\) with \(0<i<p\). Thus close returns of \(0\) occur at
multiples of \(p\), and the hybrid conjugacy carries them to returns
of the critical point of \(P_b\). For the identity this is immediate.
The parameter \(b\) is nonrenormalizable and nonregular, hence lies in
\(J\) apart from the endpoints already identified. The images of those
endpoints and of \(E\) over all windows form a countable set.
Lemma~\ref{lem:tiles} now puts \(b\) in every \(A_m\), proving coverage.
\end{proof}

\section{Computing the tuned intervals}

\begin{lemma}\label{lem:tuning}
The real tuning maps \(T_W\) can be indexed effectively by their
centers. Given such a center and a rational \(b\in(-2,0)\), the real
number \(T_W(b)\) is computable uniformly. In particular, the sets
\(U_m\) are uniformly effectively open relative to \(K\).
\end{lemma}

\begin{proof}
For each \(p\), isolate all real roots of \(P_c^p(0)=0\) and retain
those at which \(0\) has exact period \(p\). This enumerates the real
superattracting centers. The tuning correspondence associates one copy
to each such center, with the period-one center representing the
identity. See \cite[\S\S2.3.3, 2.3.8]{LyubichRS} for the renormalization
windows and \cite[section on renormalization and tuning]{Tiozzo} for
the correspondence with hyperbolic components.

We first compute the image of a model center of period \(r\) under
tuning at a center of period \(p\). Reflect the phase coordinate so
that the critical point is a maximum. Write the outer kneading word
as \(S\mathsf C\) and the model word as
\(v_1\cdots v_{r-1}\mathsf C\), where \(\mathsf C\) denotes a hit at
the critical point. The word of the tuned center is
\[
       S u_1 S u_2\cdots S u_{r-1} S\mathsf C .
\]
For \(r=1\) the word is simply \(S\mathsf C\). In general, \(u_i=v_i\) when \(S\) contains an even number of right symbols,
and \(u_i\) is the opposite symbol otherwise. Between visits to the
restrictive interval the itinerary follows \(S\), and its right
parity determines the orientation of the return. This is the star
product of kneading words \cite[\S4]{BlokhMisiurewicz}. Algebraic
comparison gives the words of all real centers of exact period \(pr\).
Precisely one has the prescribed word by rigidity for periodic
critical orbits \cite[Ch.~II, Theorem~10.1]{deMeloStrien}. This
identifies the tuned center by a finite search.

For each model center and each rational \(t\in(-1,1)\), pair the
parameter of multiplier \(t\) in its component with the parameter of
the same multiplier in the component of the tuned center. Multiplier
uniformization and real symmetry give a unique such parameter in each
component \cite[Theorem~6.5]{Milnor}. Both are algebraic. To compute them, isolate the component of the real, semialgebraic set of the
specified exact attracting period that contains the center, then impose
the multiplier equation there. These pairs lie on the graph of
\(T_W\), since hybrid conjugacy preserves the multiplier of the
restrictive return cycle.

The model coordinates of the pairs are dense in \((-2,0)\).
Indeed, hyperbolicity is dense by \cite[Density Theorem]{LyubichII},
and rational multipliers give a dense set in each real hyperbolic
component. Enumerate pairs until two model coordinates strictly bracket
\(b\) and the corresponding image coordinates differ by less than the
requested error. The comparisons are between algebraic numbers.
Continuity guarantees that the search stops, and monotonicity puts
\(T_W(b)\) between the two image coordinates, in either orientation.
Enumerate basic intervals \((a,b)\) covering \(A_m\) with \([a,b]\subset J\).
For each, enumerate all rational intervals with closure strictly between
\(T_W(a)\) and \(T_W(b)\). Their union over \(W\), intersected with \(K\),
is \(U_m\).
\end{proof}

\section{The logistic parameter}\label{sec:logistic}

For \(3/4\leq\lambda\leq1\), the affine change of phase coordinate
\(z=4\lambda(1/2-x)\) conjugates \(f_\lambda\) to \(P_c\), where
\[
 c=2\lambda-4\lambda^2,\qquad
 \lambda=\Lambda(c)=\frac{1+\sqrt{1-4c}}4,\qquad -2\leq c\leq-3/4.
\]
The image of \([0,1]\) is \([-\beta,\beta]\), where
\(\beta=2\lambda\) is the positive fixed point of \(P_c\). Every real
orbit outside this interval escapes, so the two maps have the same
attracting cycles in these coordinates. For \(0\leq\lambda<1/4\) the
origin is attracting. For \(1/4<\lambda<3/4\) the fixed point
\(1-1/(4\lambda)\) has multiplier \(2-4\lambda\) and is attracting.
Thus the interval through \(3/4\) contributes exactly \(3/4\)
to \(|\Hlog|\). 

Now set \(V_m=\Lambda(U_m\cap(-2,-3/4))\). The inverse parameter
map is computable and monotone, so the \(V_m\) are uniformly effectively
open by Lemma~\ref{lem:tuning}. Since
\( |\Lambda'(c)|=1/(2\sqrt{1-4c})\leq 1/4\) here, it takes null sets to
null sets and multiplies lengths by at most \(1/4\). Hence
\[
       |([0,1]\setminus\Hlog)\setminus V_m|=0,
       \qquad |\Hlog\cap V_m|\leq \tfrac14 B\theta^m .
\]
The finite-period polynomial tests of Section~\ref{sec:criterion}, with \(x\in[0,1]\),
enumerate \(\Hlog\). Lemma~\ref{lem:criterion} proves
Theorem~\ref{thm:main}.

\begin{corollary}
Given a positive rational \(\varepsilon\), one can compute a period
\(P\) for which the total measure of parameters with attracting period
greater than \(P\) is less than \(\varepsilon\).
\end{corollary}

\begin{proof}
Let \(h_P\) be the measure of the parameters with attracting period
at most \(P\). It is a finite sum of lengths of intervals with
computable algebraic endpoints, uniformly in \(P\), and
\(h_P\uparrow |\Hlog|\). Use Theorem~\ref{thm:main} to find a rational
upper bound \(u<|\Hlog|+\varepsilon/2\). Search for \(P\) with
\(h_P>u-\varepsilon\). This strict test eventually succeeds.
\end{proof}

The proof gives computability of one fixed real. The rationals
\(B_*,\theta_*\) in Lemma~\ref{lem:criterion} can be built into a
single program that works for every requested precision.

\appendix
\section{Certified numerical bounds}\label{app:upper}

In the logistic parameter \(\lambda\in[0,1]\), the certified bounds are
\[
           \boxed{\;0.90349003425<|\Hlog|<0.991615529289\;}.
\]

\smallskip
\noindent\textit{Lower bound.}
Galias \cite[Eq.~(10)]{Galias} certified that the periodic windows
in \(a\in[3,4]\) for \(x\mapsto ax(1-x)\) have total length greater
than \(0.613960137\). Divide by four to pass from \(a=4\lambda\)
to \(\lambda\), then add the \(3/4\) from attracting fixed points
(Section~\ref{sec:logistic}).

\smallskip
\noindent\textit{Upper bound.}
The calculation certifies Cantor subsets of \([0,1]\setminus\Hlog\)
with combined length greater than \(0.008384470711\). Work in
\(t=c+2\) and start with the puzzle interval
\((\alpha(c),-\alpha(c))\). A finite itinerary of returns to nested
pieces around \(0\) determines a parameter interval, or \emph{tile}.
Interval arithmetic along the inverse branches gives a subinterval
of the tile and bounds the annular moduli in phase and parameter space.

The moduli bound the fraction lost to returns that reach the next
critical piece after only a few noncentral excursions
\cite[Lemma~4.2 and \S5.1]{AvilaLyubichShen},
\cite[Lemma~2.2]{AvilaKahnLyubichShen}. The verifier computes the
early losses. Once the moduli are large enough, requiring at least
eight noncentral excursions at every later level removes less than
\(0.002\) of the length then remaining. The retained parameters
either fail to return or have unbounded first return times. An attracting period-\(k\)
cycle would put \(P_c^k(0)\) in every critical piece, bounding the
return times by \(k\) (Lemma~\ref{lem:tiles}).

The verifier converts to logistic length using the Jacobian
\(1/(2\sqrt{9-4t})\). After accounting for overlaps, the initial
return orders \(3\) through \(6\) contribute more than \(0.008283145871\).
The disjoint orders \(7\) through \(17\) add at least \(0.000101324840\).

\smallskip
\noindent\textit{Example.}
A tile with successive first return times \(4\) and \(14\) contains
\([0.066100,0.066124]\) in \(t\). At least \(0.26993889\) of the
\emph{whole tile's} \(t\)-length is nonhyperbolic. Using the
subinterval's length and \(|d\lambda/dt|\ge1/6\), the tile contributes
at least
\[
       0.26993889\,\frac{0.066124-0.066100}{6}
       =1.07975556\times10^{-6}.
\]
The supplement gives the full proof. Run \verb|python3 verify_regions.py| for
the upper bound, or add \verb|--example| for this tile.

\end{document}